\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\PP}{\mathcal P}

\newcommand{\Z}{\mathbb Z}
\newcommand{\GL}{\mathrm{GL}}
\title{Euler's constant and the exponential integral\\over ordinary periods}
\author{Christopher D. Long}
\date{4 January 2027}
\hypersetup{pdftitle={Euler's constant and the exponential integral over ordinary periods},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Assuming the arithmetic interpolation comparisons of OpenAI and Gu,
we prove that Euler's constant and the exponential integral at one
are each transcendental over the field generated by ordinary periods
and $e$. With a separate input on $e$, this gives algebraic independence of each of
$(e,\gamma)$ and $(e,E_1(1))$ over ordinary periods. This implies the case $\alpha=1$
of a conjecture of Fres\'an and Jossen. The first pair extends to
every positive-order Gamma derivative at a rational nonpole.
We construct calibrated frames of ordinary periods by changing
columns at an intermediate Brownian stopping time. A scalar
correction within each complex comparison permits coefficients
from a fraction field.
\end{abstract}

\section{Statements and comparison inputs}
Let $\PP$ be the algebraic closure in $\C$ of the fraction field
of the Kontsevich--Zagier period ring. Put
\[
 z=e^{-1},\qquad y=E_1(1)=\int_1^\infty e^{-s}\frac{ds}{s},
 \qquad \delta=e\,y,\qquad \beta=2\pi i .
\]
Thus $\delta$ is the Euler--Gompertz constant. Write $\gamma$
for Euler's constant.
\begin{theorem}\label{pair}
Assume the arithmetic interpolation framework of \cite{I,II}
and the comparison results of \cite[Sections 2--7]{Gu} as
specified below. Then each of $\gamma$ and $y$ is transcendental
over $\PP(e)$. If in addition $e$ is transcendental over $\PP$,
the pairs $(e,\gamma)$ and $(e,\delta)$ are each algebraically
independent over $\PP$.
\end{theorem}
For the additional input we use \cite[Proposition 8.1]{LL} at
argument one, including the hypotheses of its Section 2(i)--(ii)
and \cite[Theorem 7.3]{Mono}.
We make the logical separation explicit because the first
assertion does not require this input. The cited recent preprints
are taken as mathematical inputs throughout.

Independence from ordinary periods as in
\cite[Corollary 131.2]{ATC} and \cite[Proposition 5.8]{Leb}
does not by itself allow adjoining $e$. Gu's comparison for
$\gamma,\delta$ and its extension in \cite{Triple} concern
rational coefficients. We develop the coefficient construction
of \cite{One,Fraction} here. For example, at $A=Z$ and $B=Z^2$
every translate in $X$ of $(A-Z)X+B-Z^2$ vanishes. Eliminating
both formal coefficients by a unit ideal argument would fail.
We work instead with their numerical values, keeping a power
of a fixed nonzero denominator through each complex run.

Sections 2--5 prove the frame construction. Section 6 gives
the full matrix theorem. For Theorem~\ref{pair} only the moving
boxes of Lemma~\ref{boxes} and their descent in Section 7 are
needed. Sections 8--10 give the coefficient argument. We use
Gu's analytic lifts, the arithmetic transfer and size estimates,
the path and Green function bounds, and the final exponential
obstruction. We give the changes to the requests, including
the direction of the cost comparison, explicitly.

\paragraph{Calibration.}
Write II for \cite{II}, $k=\overline{\Q}$ and $\beta=2\pi i$.
Use an equipped complex passage of II, Sections 8.5--8.6, with a
fixed finite Galois field $K_0$ containing $i$ and the finitely
many algebraic coefficients required. In the terminology of II,
Definition 8.5, calibration of a matrix $C$ with $s$ independent
columns means transport of the request $C Q_h^{\oplus s}$ in the
empty-base fibre, at W precision and with sampling. We use II's
wide entries and wide left inverses. Here polynomial bounds are
in II's $L$, and fixed means independent of $L$. All systems,
paths defining values and varieties are fixed before growing any
powers. We will use the following property repeatedly.
\begin{equation}\label{star}
   (\Sym^m C)\otimes A\quad\text{is calibrated for every
   polynomially bounded }m\ge0
\end{equation}
for any already calibrated auxiliary constant $A$ on the same
passage. We require uniformity for polynomial lists with common
bounds. This permits successive use a fixed number of times.

\begin{theorem}\label{main}
Subject to the arithmetic interpolation framework of
\cite{I,II}, with the extension of the two-cluster argument
proved below, \eqref{star} holds for the period matrix of any
fixed effective Nori motive over $\Q$, in rational Betti and
algebraic de Rham bases. In particular this includes
$H_n(X,Y;\Q)$ paired with algebraic de Rham cohomology,
with columns indexed by cycles. For objects in the Tate
localization the conclusion is up to a fixed nonnegative Tate
rescaling. For elliptic curves the construction uses II directly.
\end{theorem}

A pair over a number field can be viewed over $\Q$ by composing
structure maps. Over $\C$ take the summand of the chosen embedding,
using the algebraic idempotent on de Rham coordinates and the
rational choice of component on Betti coordinates. For an arbitrary
finite list a common $K_0$ suffices. A matrix assembled from
unrelated entries of periods has no such assertion.

\paragraph{Linear rules.}
We spell out the closure operations used below. Work in a full
comparison $P:B_{\C}\to D_{\C}$ with rational Betti space $B$
and algebraic output space $D$. We sometimes know calibration
only for $P|_W$ on a rational subspace $W$, with no algebraicity
assumption on $P W$. If a fixed algebraic output map $f$ corresponds
via comparisons to a rational map $g$, taking its image gives the
request on $gW$. If $f$ is injective, taking a preimage of a
request on $W'$ gives the request on $g^{-1}W'$. Indeed in
comparison coordinates the latter intersection is computed by
rational elimination on $g$ and a basis matrix for $W'$. Complete
bases of the intersection on each side to bases of the sum.
In these coordinates the intersection is coordinatewise, by
the rational symmetries of $Q_h$ in II, Section 6.4. This
calculation uses the comparisons to compute lengths separately
at the two ends. Only $f$ must have carried graph. For a
constant matrix over $K_0$ of polynomial size and bit bound,
apply the calibration disk lemma of II, Section 6.8 to the
constant germ between trivial connections at the equipped pins.
The residue and derivative are zero. With the powered marking
of II, Section 8.6, this gives graph error $L^{O(1)}/R$ in
length units. Trivial connections pull back from the empty
base by II, Section 6.4. After this identification and removal
of the replicated index the graph is independent of $R$.
Let the aperture grow as in II, Corollary 8.8.
Thus lengths agree and II, Lemma 8.7 applies. A surjective image is allowed.
We take preimages only along injections.

The same proof works tensored with $A$ using its independent
columns as additional coordinates, and in symmetric powers.
for subspaces $U,V$ one has
$\Sym^m U\cap\Sym^m V=\Sym^m(U\cap V)$ inside the ambient
symmetric power, by adapted bases. For $m=0$ use the unit
separately. Finite direct sums use the multidegree decomposition
and successive auxiliary factors. Sums in a common comparison
are images of direct sums. All changes on labels are rational,
including the ones obtained by minors. Ranks and bit sizes
remain polynomial by fixed original ranks, multinomial expansion
and determinants. These rules give \eqref{star} for subquotients
by compatible maps. They do not license extraction of a single
column from an arbitrary calibrated matrix.

\section{Elliptic curves}
Over $k$ put the curve in Legendre form
$y^2=x(x-1)(x-\lambda)$, $\lambda=\lambda_0\ne0,1$.
Take $\lambda=\lambda_0(1-w)$, with pin $w=1$ and sink $w=0$.
For the differential $dx/y$ take the oriented double lift from
$0$ to $\lambda$ near positive zero. Its integral divided by
$2\pi$ is
\[
 f(\lambda)=\pi^{-1}\int_0^1
 \frac{dt}{\sqrt{t(1-t)(1-\lambda t)}}
 =\sum_{a\ge0}\binom{2a}{a}^{\!2}(\lambda/16)^a.
\]
The beta integral gives the coefficients. Their recurrence gives
the following system for $(f,\lambda f')^t$.
\[
 \frac{dY}{d\lambda}=
 \begin{pmatrix}0&1/\lambda\\
 1/(4(1-\lambda))&1/(1-\lambda)
 \end{pmatrix}Y .
\]
The residue at zero is nilpotent and the seed starts at $(1,0)^t$.
At one the scalar equation has double exponent zero. The integral
diverges logarithmically by comparison near $t=1$ with
$[s(s+1-\lambda)]^{-1/2}$, $s=1-t$. Thus a turn $T$ at one
adds a nonzero single-valued solution $b$ to the seed $v$, with
$Tb=b$. These are independent. They are rational cycle labels
in a common normalization. The two de Rham rows are independent
at every ordinary point. They are the differential and its
Gauss--Manin derivative times $\lambda$, and the solution
determinant never vanishes there by the differential system.
Continuation to any chosen branch preserves the rational lattice
up to rational basis change.

The $m+1$ columns $(v+jb)^m$, $0\le j\le m$, span by Vandermonde.
Each uses one peripheral block, with winding $o(R_P)$ at large
enough aperture. Regular singular bounds on sectors give the
required polynomial log bounds for the frame and inverse, also
after taking powers. The nilpotent residue and algebraic initial
value meet II, Section 6.8. Apply II, Theorem 8.6 and Corollary
8.8 with the indicated seed power tensored with $A$. To undo
normalization first supply $\beta^m A$ by the logarithmic
construction in II, Lemma 9.1 with a trivial connection
on the outputs of $A$ and the seed tensored with its columns.
At the ordinary sink the logarithmic frame is a rational
lower triangular change on the right of $\operatorname{diag}(1,\beta,\ldots,\beta^m)$.
Undo that change on labels and project to the last block.
The tensor with $A$ has the same property since this change
is rational and independent of $A$. Then use $2\pi=\beta/i$. This proves \eqref{star}
for first and second kind periods together. No numerical
independence of the elliptic entries is required.

\section{An orbit with short final continuations}
The hypotheses for the general construction are a fixed regular
singular system over $K_0(w)$, ordinary at zero, logarithmic with
nilpotent residue at one, and a holomorphic seed there with
algebraic initial value. Suppose its continuations span a
regular frame with rational monodromy and rational seed label $v$
in $V=\Q^s$. Allow a rectangular frame. Suppose the connected
algebraic monodromy group has unipotent solvable radical.

Let $\Gamma$ be the monodromy group and $G$ its Zariski closure.
Let $H$ be the stable term of the derived series of $G^\circ$.
It is connected, normal in $G$, defined over $\Q$, and perfect.
The quotient $G^\circ/H$ is unipotent since the semisimple
Levi factor lies in every derived term. Hence
$N=\Gamma/(\Gamma\cap H)$ is finitely generated virtually
nilpotent. Word lengths use fixed symmetric generators.
Write
\[
 R_m=\langle (g v)^m:g\in\Gamma\rangle_{\Q},\qquad
 W_m=\langle (g v)^m:g\in\Gamma\cap H\rangle_{\Q}.
\]

\begin{lemma}\label{short}
$R_m$ has an orbit basis with words of length at most
$\dim\Sym^m V$. For $W_m$ one can use words of length
$O(\log(m+2))$ in a fixed finite subset of $\Gamma\cap H$.
\end{lemma}
\begin{proof}
For the first bound, the span by word balls grows strictly until
stable. For the second, $\Gamma\cap H$ is dense in $H$ by
taking successive commutators of the dense subgroup of
$G^\circ$. A finite subset generates a dense subgroup. Indeed
maximize the dimension of the closure of a finitely generated
subgroup. Its identity component is unchanged by adjoining
any finite list, hence normal in $H$. In the quotient the
dense image is locally finite. Finite subgroups of a fixed
$\GL_a(\Q)$ have bounded order, by preserving a lattice and
reducing modulo three (the principal kernel is torsion free
by the binomial expansion). Use a faithful rational representation
of the quotient. The image is therefore finite, and connectedness
finishes the argument.

For this fixed symmetric list use the first bound to select
a basis for $W_m$, since density gives the same span. Its nonzero
maximal minor has numerator and denominator of polynomial bit size
in $m+2$. Choose a prime of polynomial size missing that numerator,
all fixed denominators and the finite exceptional set in
\cite{SGV}. This is possible by the prime number theorem.
The reduction of the subgroup has diameter $O(\log p)$ by
\cite[Theorem 1]{SGV}, since it has size at most $p^{s^2}$
and uniform expansion. Replace the basis words by short words
with the same reductions. Their minor remains nonzero over
$\Q$. The trivial group needs only the empty word.
\end{proof}

\section{Reaching the right coset}
\begin{lemma}\label{walk}
Fix a small closed disk $D$ in the compact core of the punctured
sphere, trivialized in the cover with deck group $N$.
From any point of $D$ one can stop Brownian motion back in $D$
with any prescribed deck displacement of length at most $M$
with probability at least $(M+2)^{-C}$. This assertion concerns
a success event of a randomized stopping rule. On success one
may bound the logarithmic depths and the number of local chart
steps by polynomials in $M+2$.
\end{lemma}
\begin{proof}
For background on discretizing covering diffusions see
\cite{Lyons}, and on splitting a minorized kernel see
\cite{Nummelin}. We give the probability argument needed here.
Use spherical time, which changes no continuation. Sample at
integer times and take the trace chain on all lifts of $D$,
using first return at positive integer time. Return time has a
uniform geometric tail by compactness and strict positivity of
the spherical heat kernel. Punctures are polar. The trace kernel
$K$ is symmetric for lifted area. Reverse the paths with all
intermediate integer positions outside the disks. It commutes
with deck transformations. Let $\Pi$ average normalized area in
the same disk. One-step heat killed in a slightly larger disk
minorizes $a\Pi$ for a fixed $0<a<1$. Split
$K=a\Pi+(1-a)K'$ and regenerate on the first $\Pi$ step.
This can be done after each return by marking the actual path
with conditional probability given by the Radon--Nikodym ratio
of the subkernel to $K$. Equivalently mark only one-step
paths staying in the larger disk, accepting with probability
$a$ times the normalized area density divided by the killed
transition density there. The residual endpoint kernel is
then exactly $(1-a)K'$. For the initial reset from an arbitrary point,
require a marked one-step return from the killed subkernel,
of constant probability.

From a uniform start the disk increments between regenerations
are independent with common law $\mu$. Indeed the last marked
step resets position uniformly independently of the disk index.
The disk transition is the compression
\[
  a\sum_{j\ge0}(1-a)^j\Pi(K')^j\Pi .
\]
It is symmetric and invariant under deck transformations, hence
$\mu$ is symmetric. It charges the identity and each of any
fixed finite generating list. For a nonidentity generator one
can follow its loop in a tube in unit time, returning in the
desired sheet, then regenerate. These claims also follow from
positivity of killed heat kernels along a finite disk chain.

We record the tail estimate because the walk need not have
finite first moment. For $u$ regenerations and risk $\delta$
one can bound total spherical time polynomially in
$u+1,\delta^{-1}$ by the geometric bounds (or conditional
expected time and Markov's inequality). Up to time $t$, the
chance of approaching a puncture to log depth $B$ is at most
$C(1+t)/B$. Use a nonnegative smooth cutoff of minus the
logarithm of local coordinate modulus, with bounded Laplacian
off the puncture, stopped at depth $B$. Include infinity.
Until this cutoff the expected count of full local chart exits
is $O(1+B^2)$ by summing the squared log-distance martingales
as in II, Proposition 8.2. More explicitly, at each exit from
a disk of radius a small fixed multiple of the nearest finite
puncture distance, the corresponding log increment has fixed
positive second moment. Stopping early loses at most a constant
times the probability of that stop, with bounded increment.
The stopped log squares telescope. Integer-time interruptions
can add $O(t+1)$ to this estimate. Each chart change costs
bounded word length for fixed core charts and overlapping
collar sectors. Thus outside risk $\delta$ the total word length
and chart count are polynomial in $u+1,\delta^{-1}$.
The initial reset obeys the same bounds.

Put $f_t=\mu^{*t}$ on $N$. With risk $1/2$ and polynomial
volume growth this gives $\|f_t\|_2^2\ge c(t+1)^{-b}$
by Cauchy--Schwarz. Here polynomial growth follows, for example,
by collecting words in a finite-index nilpotent subgroup
\cite{Bass}. For a large integer $T_1$ there is
$t\in[T_1,2T_1]$ with
\[
 1-\|f_{t+1}\|_2^2/\|f_t\|_2^2=O(\log T_1/T_1)
\]
by multiplying the ratios. For left translation $L_g$,
\[
 \|f_t\|_2^2-\|f_{t+1}\|_2^2=
 \tfrac12\sum_{g,h}\mu(g)\mu(h)\|L_g f_t-L_h f_t\|_2^2.
\]
Taking the identity and each generator, then telescoping along
words, gives $\|L_n f_t-f_t\|_2\le
C M\sqrt{\log T_1/T_1}\|f_t\|_2$ for $|n|\le M$.
Choose $T_1$ a sufficiently large multiple of $(M+2)^4$.
Symmetry now gives
$\mu^{*2t}(n)=\langle L_n f_t,f_t\rangle\ge\|f_t\|_2^2/2$.
Cut off the construction with risk below half the resulting
lower bound. This proves the assertion, including for a finite
or trivial quotient.
\end{proof}

\section{Changing columns during the heat comparison}
\begin{lemma}\label{general}
The regular frame of Section 3 at zero satisfies \eqref{star}.
\end{lemma}
\begin{proof}
First restrict the symmetric frame to $R_m$, tensored with $A$.
Use the orbit basis in Lemma~\ref{short} times the auxiliary
basis, of total size $d$. Put $b_1=\dim W_m$. We can assume
$d>0$. Monodromy, inverses, basis inclusions and changes have
polynomial rational bit bounds by word length and minors.
A fixed regular singular system has at most power growth for a
fundamental matrix and its inverse on standard sectors. This
gives II's wide bounds on polynomial logarithmic ranges, also
for these restricted powers by expansion and left inversion.
The symmetric connection is the sum on tensor factors, so the
pole set stays fixed and the residue at one stays nilpotent.
The seed power times the identity on the auxiliary outputs is
a horizontal germ with initial value over $K_0$ killed by the
residue. It meets II, Section 6.8. In fact the connection is a fixed
rational system on each factor. One fixed denominator clears
its poles after including the simple pole at the pin.
On powers the numerators are sums with integer multiplicities
at most $m$. The pin recurrence in degree $n>0$ inverts
$nI$ minus a nilpotent matrix, with a finite geometric series
of polynomially bounded length. The initial coordinates have
polynomial bit bounds by the multinomial formula. Use this germ times $A$ as
the list of seeds.

We replace condition 3 of II, Theorem 8.4. In its notation
write $f_S(u),f_P(u)$ for the mean costs of the full requests
at shift $u$ against the given zero-energy data at sinks and
pins. Let $\epsilon$ bound the seed cost under arbitrary pin
sampling conditional on the component. We show, at W precision,
\begin{equation}\label{gain}
 f_P(u)\le f_S(u),\qquad
 f_S((1-pq)u)\le f_P(u)+db_1pq\epsilon ,
\end{equation}
for positive $p,q$ with polynomial reciprocals. The first
inequality is unchanged. The second needs two stopping stages.

\paragraph{Cutoffs and the filtration.}
We work on the completed natural Brownian filtration of II,
Section 3.3. Lemma~\ref{walk} is used only for a lower bound
on an ordinary hitting event. In particular, we will never
need a heat comparison with an extra independent random
variable. As in II, Section 8.4, replace the starting data
by prediction from the other cluster using zero energy and
II, Corollary 7.10. In the direction from sinks to pins
only the pins supply merger circles.

Choose the reference point inside $D$ and fix paths within
$D$ to identify labels. Fix a standard error exponent $D_0$.
Use two successive sets of safety cutoffs as in II,
Proposition 8.2, one up to the intermediate stop or merger,
the other, reset at the intermediate stop, up to merger.
They bound log depths and the number of chart exits by
polynomials in $L$. Each can have failure probability at
most $\delta\le L^{-D_0}$, the second uniformly conditional
on the stopped history since it starts in the fixed disk.
We may decrease $\delta$ by any further fixed power of $L$.
The lower bounds used below are chosen before these cutoffs.
Stopping a step early at entry to $D$ or at the intermediate
stop adds at most two interruptions to the chart count.

\paragraph{First stage.}
From each sink first hit the closed disk $D$. Require that
this first entrance precedes merger and follows the reverse
standard route up to homotopy relative to the trivialization
in $D$. This has probability at least $\alpha=L^{-O(1)}$
by the zero collar estimate of II, Section 8.4, followed by
a tube in the compact core, chosen to avoid $D$ until its
last segment. A standard route can be chosen this way.
The law of the entrance point restricted to this event has
no atoms since points are polar. In boundary order divide
this subprobability into $d$ equal pieces. On piece $i$,
target the starting column with label $(g_i v)^m$ and its
specified auxiliary index.

From entrance take the first hit of the lift of $D$ with
continuation class $\bar g_i^{-1}$ in $N$, allowing immediate
success for the identity. With left action on labels this
means that the resulting monodromy $a$ satisfies
$a g_i\in\Gamma\cap H$. All endpoints in $D$ are compared
by the fixed trivialization. This is a stopping time for
the lifted continuous path, itself adapted to the base path.
If the entrance failed or a merger occurs first, use ordinary
continuation to merger without a basis change.

The hit precedes merger with conditional probability at least
$\xi=L^{-O(1)}$ uniformly on the piece. Indeed apply
Lemma~\ref{walk} with $M=\dim\Sym^m V$ and the strong Markov
property. Every successful auxiliary path visits that lift by
the time of its marked return. Its depth about one is bounded
by a polynomial in $M+2$ independent of aperture, strictly
less than $R_P-O(1)$ at sufficiently large aperture. It
therefore avoids merger up to that visit. Forgetting all marks
bounds the probability of the unmarked first hit from below.
No claim about its endpoint distribution is needed. If the
deck convention uses inverse continuation, label the sheets
by inversion. The word ball bound is invariant under inversion.

Each indexed success now has probability at least
$\alpha\xi/d$ before safety cutoffs. Take
$p=\alpha\xi/(2d)$ and $\delta\le p$. Thin each success
surviving the first cutoff to mass $p$ by sweeping its
\emph{original entrance angle} within its piece, separately
at each start. Even after restriction to success this angle
has no atoms. More precisely the submeasure of entrance
angles on surviving successes has a continuous distribution
function starting at zero and ending at mass at least $p$.
The decision is measurable at the hit, using
a deterministic threshold fixed in advance. Write $A_i$ for
the disjoint retained events and $\sigma$ for the hit on
these events. Discarded hits continue without a basis change.
For all hits, retained or discarded, reset the continuation
cutoff there. We never restart Brownian motion with a biased
law.

\paragraph{Second stage.}
At a retained hit use the short basis of $W_m$ from
Lemma~\ref{short} in the chosen auxiliary index. Complete it
to a rational basis of the full label space. For each short
direction $l$ the reverse word has $O(\log(m+2))$ fixed
loops. Compact tubes have a fixed positive probability per
loop uniformly from $D$. Following these loops and the pin
route, then merging before exit from the pin collar, takes
that direction to its seed. The last assertion uses the
single-valued seed and the logarithmic barrier of II,
Section 8.4. Thus each event has conditional probability at
least $2q=L^{-O(1)}$ given the full stopped history, by the
strong Markov property. Take $\delta\le q$ as well.
Thin the successes within the second cutoff to probability
$q$ by sweeping the ordered merger circles and their arcs.
These conditional distributions have no atoms, and measurable
thresholds are obtained as quantiles using rational cuts.
Call the resulting events $B_{il}$ on $A_i$. For every
component and start,
\[
 \Pr(A_i)=p,\qquad
 \Pr(B_{il}\mid\mathcal F_\sigma)=q\quad\text{on }A_i,\qquad
 \Pr(A_i\cap B_{il})=pq .
\]
Here $p,q$ can depend on the aperture bound but are common
to all indices and independent of $D_0$. In particular no
second-stage success is required to survive a random amount
of unused first-stage time.

\paragraph{The inclusion at the stop.}
After the stop, assign terminal shift zero to short direction
$l$ on $B_{il}$ and $u$ otherwise. Give the complement shift
$u$. At cutoffs give all columns shift $u$ and charge their
full possible cost. Conditional averaging gives common shift
$(1-q)u$ on the short block at the stop. Before the change
give just the selected incoming column shift $(1-q)u$ there,
all others shift $u$. Indeed, if $Y$ is the continued incoming
basis and $X$ the outgoing basis in the same fibre, write
$Y=XC$. With the short columns first, the $i$th column of
$C$ is supported in rows $1,\ldots,b_1$. The other columns
are unrestricted. Thus
\[
 C_{lj}\ne0\ \Longrightarrow\
 u(1-q\,{\bf1}_{j=i})\ \ge\
 u(1-q\,{\bf1}_{l\le b_1}).
\]
The bit bounds follow from II, Section 8.2 and minors.
By the criterion following II, Proposition 6.9 the incoming
request is contained in the outgoing one, giving the required
upper bound against the same prediction. This is a pointwise
inclusion at a fixed site. It requires no averaging theorem
for a stationary random change of basis. On all other branches
keep the incoming basis and assign shift $u$ at the first-stage
endpoint. Before the stop the shift for $j$ is consequently
$u(1-q\Pr(A_j\mid\mathcal F))$ at a history with information
$\mathcal F$. At departure it is $(1-pq)u$ for every $j$.

\paragraph{Exact sampling and errors.}
Use the local inequality of II, Proposition 7.13, on chart
steps stopped also at the indicated hitting times. In each
ordinary instance include in finite sampling the conditional
continuation probabilities for every $A_i$, $A_i\cap B_{il}$,
each actual merger index through the cutoffs, and safety
failure. The list is finite even when the mesh size exceeds
every polynomial. These are bounded measurable functions of
Brownian histories. II, Section 7.7 permits exact preservation
at each sampled parent. The two types of histories are distinguished at the hit itself.
The next moving step uses the new columns only after the
pointwise comparison. On a chart before the hit the next
time is the minimum of the usual exit or merger, the cutoff
and the first hit. These are bounded spatial stops within
the same chart. Brownian time changes leave the exit measures
unchanged. The additional constraints are on
the sample weights, not additional rows in the heat inequality.
In detail, sample each step preserving
the integrals of the conditional probabilities at its end,
then do the same at each retained child. Backward induction
on remaining depth gives the original probabilities at all
retained nodes. At a switch node the conditional identities
therefore hold separately for each short direction before
taking the incoming inclusion. This argument samples no
prediction or transfer as a function on continuous path space.

Take child averages on moving edges within either basis.
Telescope the numerical costs as in II, Section 7.3, padding
with identities after termination. At each level one may
mask the stopped nodes and pad to common shapes. Complete
the short basis using the fixed reference basis in a
deterministic order. Uniform bounds apply on all retained
histories by the cutoffs. Only polynomially many levels and
column indices are charged. This procedure uses predictions
on the original tuple with sampling and preserves its
component marginal throughout.

\paragraph{Accounting.}
At a merger charge the full cost at $u$ and an additional
seed cost for each joint success. The first term uses the
unconditional merger law. The through-cutoff mass at each pin
is at most its unrestricted hitting probability, within
relative $O(e^{-R_P})$ of uniform by II, Section 8.4.
The total safety loss is bounded by $2\delta$ times the full
polynomial length bound. For each $(i,l)$, conditioning on
$A_i\cap B_{il}$ preserves the weights of starts and components
since its probability is identically $pq$. The conditional
pin law can be arbitrary. The seed hypothesis with sampling
therefore charges at most $pq\epsilon$ in mean for this term
at W precision. Summing and letting $D_0$ be arbitrarily
large proves \eqref{gain}. Specifically, the discarded term
is at most $2\delta d h b_0/(Tb)$, whose polynomial prefactor
is independent of $D_0$. Both sides of \eqref{gain} are
independent of the choice of cutoffs. The bounds are uniform
in $u$ by choosing a worst internal value to any fixed
precision, as in II, Section 8.4.
Starting at shift $h$ of cost
zero and iterating $\lceil j/(pq)\rceil$ times gives
\[
    f_S(0)\le (j+1)db_1\epsilon+e^{-j}d h b_0/(Tb)
\]
in II's length units with scale $Tb$. The only new factor
in the first term is the size of the short basis. It is
polynomial independently of the aperture. In particular no
reciprocal hitting probability multiplies $\epsilon$.

Now II, Theorem 8.3 needs only the regular frame. In Theorem
8.6 keep the source realization and seed comparison, and use
the preceding estimate with $j=L$ at recovery. The error is
still $L^{O(1)}/R$ at aperture $R$, with exponent independent
of the aperture exponent. Increasing the aperture in Corollary
8.8 calibrates the restricted constant. No single long
prescribed path has been assumed likely.

Finally choose $s$ independent orbit vectors in $V$. For
$j_1+\cdots+j_s=m$ carry the tensor product of the restricted
powers on $R_{j_i}$ by $s$ successive applications with the
preceding constant as auxiliary. Sum over all compositions
allowing zeros and multiply symmetric tensors on the outputs.
On labels this surjects onto $\Sym^m V$ because it contains
every monomial in the chosen basis. The target has the same
length at both ends since the rational map
on labels has a rational right inverse of polynomial bit
size. Its image on the copies of $Q_h$ is therefore the full
direct sum at each end, as in Section 1. This gives \eqref{star}.
\end{proof}

\section{From boxes to full comparison matrices}
We use the geometric inputs in \cite{Andre,Deligne,HMS,Saito}.
We give the details because a numerical expression as a sum
of cube integrals, as suggested by \cite[Proposition 11]{Ayoub},
would by itself say too little about an entire matrix.

\begin{lemma}\label{boxes}
Let $U\to\mathbb A^n$ be affine \'etale over $k$, and suppose
the real unit cube has a continuous lift. Divide it into $2^n$
boxes by a generic rational interior point $r$, cutting parallel
to all faces. For each box with original corner $c$, put $Z$
equal to the inverse image of its boundary hyperplanes. In
$H_n(U,Z)$ there is a rational subspace containing the lifted
box on which the full period columns satisfy \eqref{star}.
\end{lemma}
\begin{proof}
Keep the faces $x_i=c_i$ fixed and vary the opposite faces
$x_i=a_i$. On a dense open in $a$-space the relative cohomology
is a vector bundle with Gauss--Manin connection and the pair
is topologically locally trivial. Here and below it suffices
to stratify a compactification including the boundary at infinity,
all face intersections and their complements, and restrict to
an open stratum of the parameter space. Take $r$ in these opens
for all corners, then restrict to $a=c+s(r-c)$. Thus $s=1$ is
ordinary. Taking an arbitrary diagonal endpoint in a
multiparameter family would not ensure this.

Over the punctured parameter line the relative system is
geometric. More explicitly, use the cone of restriction from
$U$ to the alternating complex of face intersections, with
the shift for relative cohomology. Applying direct image and
restricting to the smooth locus gives a graded-polarizable
variation of mixed Hodge structure, with comparison to algebraic
de Rham cohomology, regular singular connection and
quasi-unipotent local monodromy. These are the usual geometric
direct image and regularity theorems \cite{Deligne,Saito}.
For a concrete construction over $k$, compactify and resolve
the finitely many smooth strata and their boundaries over
the generic base, shrinking it for smooth normal crossing
models. Relative de Rham bases and the connection are defined
over $k(s)$. The integral homology modulo torsion supplies a
lattice. The connected monodromy on the sum of weight grades
is semisimple \cite{Andre}, and the kernel acts unitriangularly
on the weight filtration. Hence the connected radical is
unipotent, also on any monodromy subrepresentation by taking
the image of the group.

The small moving box defines a horizontal Betti label. Its
period vector in a rational function basis has Laurent series
with algebraic coefficients at zero. Indeed the inverse \'etale
branch at the corner has algebraic Taylor coefficients. The
relative de Rham complex over $k(s)$ is computed by global
forms on the affine intersections including $U$. Represent
a basis by cocycles and clear the finitely many scalar
denominators in $s$. Pair with the box and its oriented faces
of all codimensions. Substitution $x_i=c_i+s(r_i-c_i)t_i$
on free coordinates and termwise integration now gives the
claim, including the lower-dimensional terms. Continuation
to the final box follows the given lift along $[0,1]$.
At exceptional interior parameters bypass by small arcs. The
chosen lift extends to a complex neighborhood of the compact
cube by local \'etale inversion and uniqueness on overlaps.
The lifted chains along each bypass vary continuously in the
good family. Thus unrelated singularities on other sheets do
not change the specified chain.

Take $s=(1-w)^a$ to make monodromy at the pin unipotent.
Use a logarithmic lattice with nilpotent residue there and
an ordinary lattice at the sink. The regular singular canonical
extension is algebraic here. The exponents after pullback
are integral, and the usual integer shifts on residue
generalized eigenspaces give exponent zero in an algebraic
logarithmic lattice. Equivalently descend the unique canonical
lattice after base change. Choose one simultaneous basis over
the semilocal ring at the two points, a localization of a
polynomial PID. The transformed period vector is still Laurent.
If its first nonzero term has exponent $l$, that coefficient
is an eigenvector of the nilpotent residue of eigenvalue $l$.
Thus $l=0$. Omit a zero class. The monodromy span of this
seed on the pulled-back curve satisfies Lemma~\ref{general},
and returning to the de Rham basis at the sink is an algebraic
output change.
\end{proof}

\begin{lemma}\label{cubes}
Let $(X,Y)$ be a very good pair of dimension $n>0$ over $\Q$,
with $X$ affine, $\dim Y<n$, and $X\setminus Y$ smooth.
A rational basis of $H_n(X,Y)$ can be represented by finite
sums of lifted cubes as in Lemma~\ref{boxes}, mapped into
$X$ by algebraic morphisms over $k$. Only the total boundary
of a chain has to lie in $Y$.
\end{lemma}
\begin{proof}
Resolve the pair properly, isomorphically off $Y$, with smooth
source and simple normal crossing inverse boundary. Relative
homology is unchanged by proper excision, as is also seen by
collapsing the closed subsets. Components contained in the
boundary may be discarded. Triangulate compatibly with the
boundary components, using semialgebraic triangulation and,
for noncompact spaces, a compactification with a compatible
triangulation and removal of a small open regular neighborhood
of the omitted subcomplex. Equivalently use a locally finite
triangulation and finite chains. Take common finite supports for
the finitely many cycles. Subdivide finely, then cubulate each
simplex by the regions at its vertices in barycentric subdivision.
The region where a chosen barycentric coordinate is maximal is
a cube, parametrized by the ratios of the other coordinates to
that maximum. Face identifications are cubical. Each closed
cell lies in the smooth intersection of the boundary components
containing it, or in the ambient smooth variety if none do.

Here are details that ensure algebraic parametrizations on
\emph{closed} cubes, including common faces. On the compact
supports choose small inverse \'etale charts over $k$ on each
of the finitely many smooth intersections, with smaller charts
still covering. Refine until each cell fits in such a smaller
chart on its assigned intersection. Approximate the maps of
vertices by algebraic points there. Induct on cell dimension.
In the \'etale coordinates of the cell, approximate the original
continuous coordinate map uniformly by a polynomial over $k$.
On its boundary take the discrepancy between the already chosen
maps and this polynomial. Extend the discrepancy by
inclusion--exclusion over nonempty sets $J$ of coordinates.
\[
 \sum_{J\ne\varnothing}(-1)^{|J|+1}
 \sum_{e\in\{0,1\}^J}
 \prod_{i\in J} \big(e_i t_i+(1-e_i)(1-t_i)\big)\,
          d_{J,e}(t_{J^c}) .
\]
Here $d_{J,e}$ is the face discrepancy. On a face all terms
cancel in pairs except the desired value. The sup norm is at
most $2^n-1$ times the maximum boundary error. Add this correction
and invert the chart. Errors can be made arbitrarily small by
finite induction with uniform continuity on smaller chart
closures. The approximation is homotopic through maps of pairs.
similarly extend the prescribed boundary homotopy in the chart,
subtracting the linear interpolation of its endpoints before
extension and then adding that interpolation back. This keeps
the endpoints and the assigned intersections.

Every constructed cell map factors through an affine \'etale
scheme over the coordinate cube space with a chosen lift.
Indeed the face functions use pullbacks of the earlier charts
by coordinate projections, combined by fibre product, and
inverting the new chart is a further \'etale base change.
Use affine charts with regular coordinate maps, shrinking
to principal opens at the original small cells when necessary.
For clarity, when evaluating a face in a new affine chart one
may have to restrict the face scheme to the inverse image of
an open. Fix a projective embedding of the
smooth compactification and use standard affine opens with
principal refinements for all charts. Transition to another
such open requires inverting the coordinate ratio of the two
defining homogeneous sections (raise to the same degree).
Its pullback is nonzero everywhere on the compact face in
question. Derivative minors used for the \'etale charts can
also be inverted this way. Use these principal choices throughout.
Composing with the resolution gives the maps to $X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Use the effective very good pair generation theorem of
Huber and M\"uller-Stach \cite[Corollary 1.7 and proof of
Corollary 1.8]{HMS}. On passing to the dual realizations the
subquotient arrows reverse, and are compatible with comparison.
Thus by the linear rules it suffices to handle the pairs in
Lemma~\ref{cubes}. Dimension zero uses algebraic matrices.
In detail, compatible realization of morphisms follows also by
using the abelian category of pairs of rational Betti and
algebraic de Rham spaces with a complex comparison, with its
faithful exact Betti functor, in the universal diagram category.

Apply Lemma~\ref{boxes} to all cells in the chosen chains.
Enlarge $Y$ to $Y'=Y\cup F$ by the Zariski closures of images
of all box faces, including new internal faces. Use the full
algebraic face schemes. They have dimension at most $n-1$,
so $\dim F\le n-1$ by constructibility. Discard components of
$F$ contained in $Y$, giving $\dim(F\cap Y)\le n-2$.
All three closed sets are affine. Consequently
\[
 H_n(Y',Y)\simeq H_n(F,F\cap Y)=0 .
\]
Indeed $H_n(F)=H_{n-1}(F\cap Y)=0$ by affine homological
dimension (also immediate from the very good filtrations of
\cite[Appendix D]{HMS}). Hence $H_n(X,Y)\to H_n(X,Y')$
is injective. This is the reason to return to the original
affine pair after resolution.

Map the calibrated box spaces to $H_n(X,Y')$ and take their
sum. It contains the image of every original basis cycle by
subdivision. All maps are rational on Betti labels and algebraic
on outputs. The injective preimage rule now gives the entire
original matrix, with \eqref{star}. This use of homology avoids
any conjecture that numerical relations are motivic. In the
localized category first twist into the effective category.
we have proved calibration of $\beta^a P$ for some fixed
$a\ge0$, without assuming a rule for cancelling a Tate factor.
\end{proof}

\section{Ordinary coefficients on the original passage}
\begin{lemma}\label{desc}
For any finite subset of $\PP$ there are finitely many rows
of frames satisfying \eqref{star} over Gu's ground field
$\Q(i)$ such that the given numbers are algebraic over the
field generated by their entries and $\beta$.
\end{lemma}
\begin{proof}
Only finitely many coefficients are needed up to algebraic
extension. For clarity we give a descent which uses the original
ground field of Gu and even avoids the subquotient step.
By the numerical consequence of \cite[Proposition 11]{Ayoub}
ordinary periods are generated up to Tate inversion by integrals
of algebraic functions holomorphic on a neighborhood of the
closed unit polydisk, on affine \'etale charts over $\Q$.
Use Lemma~\ref{boxes} with rational cuts. The moving pairs
are now defined over $\Q$. After the power substitution take
the simultaneous gauge over $\Q$, by the integral exponents
and the uniqueness of the canonical logarithmic extension.
The chosen corner branch need not be rational.

Here is the descent in detail. Take a finite Galois field $F$
containing the coordinates of the lifted corner. For each
embedding $\sigma$ the conjugate corner has a local inverse
branch and hence an actual rational Betti box germ there.
Use all of them in a direct sum of copies of the same
rational connection, continuing by the same path, regardless
of whether the other branches extend over the real cube.
The period seed germs have coefficient expansions conjugate
over $F$, by the corner computation. If $(a_j)$ is a rational
basis of $F$, multiply the copies on their \emph{output} index
by the inverse of $(\sigma a_j)_{\sigma j}$. The new joint
seed is rational at the pin and the connection is unchanged.
Betti labels have not been changed. Take only the orbit span
of this joint seed. It has rational monodromy, unipotent
connected radical and independent columns, since the output
change is invertible. Thus Lemma~\ref{general} applies over
Gu's field. A component for the original embedding is an
algebraic combination of the resulting output rows. No
coordinate change by algebraic numbers on the label side
has been used.

The box integral is a linear combination over algebraic numbers
of the resulting entries. Indeed the integrated form gives
an algebraic output and the box a rational Betti label in
its orbit space. Sums, products, quotients by nonzero values
and algebraic extensions give the assertion.
\end{proof}

\section{A coefficient lemma}
Let $\boldsymbol c$ be a fixed finite tuple of complex numbers,
$R_0=\Q[\boldsymbol c]$ its \emph{numerical} ring, and
$K=\operatorname{Frac} R_0$. Assume $\beta$ belongs to $K$.
Choose $\boldsymbol c$ to consist of all entries of the rows
in Lemma~\ref{desc} and $\beta$. In this and the next two
sections fix one of
\[
               (w,t)=(u,\gamma/\beta),\quad (v,-y/\beta).
\]
Here $u,v$ are formal labels.
First suppose $t$ is algebraic over $K(z)$.
There is a polynomial $P(X,Z)=\sum_{j=0}^r p_j(Z)X^j$ with
$r\ge1$, and polynomials $q_j$, all with coefficients in $R_0$,
such that
\begin{equation}\label{bez}
 P(t,z)=0,\qquad \sum_{j=0}^r q_j(Z)p_j(Z)=b\in R_0\setminus\{0\}.
\end{equation}
If $z$ is transcendental over $K$, clear the $Z$ denominators in
a minimal polynomial and remove the content in $K[Z]$. The
removed content is nonzero at $z$. The Euclidean algorithm in
$K[Z]$ now gives a combination equal to one. Clear denominators
in $K$ in the polynomial and the combination separately. If $z$
is algebraic over $K$, so is $t$, and a relation independent of
$Z$ suffices. All elements used, including $b$, have fixed
polynomial representatives in $\boldsymbol c$. Algebraic
independence of the entries of $\boldsymbol c$ is unnecessary.
In particular \eqref{bez} is asserted after their evaluation.

Use $w$ for the normalized winding label. At turn $k$ it has value
$-t+k$. Set $R_k=P(k-w,Z)$. For any $r+1$ distinct integer turns
$J$ the identity
\[
 b=\sum_{k\in J} R_k\sum_{j=0}^r q_j(Z)[X^j]
                \prod_{l\in J\setminus\{k\}}\frac{X+w-l}{k-l}
\]
follows by interpolation at $k-w$. For an interval $\mathcal I$
of $n>r$ consecutive turns let $m=n-r$. Applying this formula
$m$ times, at each step using the first $r+1$ unused turns and
discarding only the chosen factor's index, gives
\begin{equation}\label{split}
 b^m=\sum_{\substack{E\subset\mathcal I\\ |E|=r}} H_E(w,Z)
                      \prod_{k\in\mathcal I\setminus E}R_k .
\end{equation}
Here we grouped by the final unused set as in
\cite[Lemma 2]{Triple}. For the intervals centered at zero used
below, each term has degree $O_P(m)$ in $w,Z$ and in the
representatives for the coefficients. Constants in these bounds
may depend on all the fixed choices in \eqref{bez}.
There are at most $(r+1)^m$ paths. A common denominator divides
$(c_0(n!)^r)^m$ for a fixed integer $c_0\ge1$, and the sum of
absolute coefficients grows by at most a polynomial in $n$ per
step. Thus the grouped expressions have polynomial bit size
and polynomial support in $n$, since the number of variables is
fixed. Each summand vanishes at $w=-t+k,Z=z$ for $k\notin E$
in $\mathcal I$.

\section{Obtaining the scalar columns}\label{sec:scalar}
At width $h$, a request on columns $Y_j$ at zero shift is the sum
of the images $Y_j Q_h$ in the fibre. The cost $\ell(S,D)$ is the
normalized length of $(S+D)/D$. Gu \cite[Section 3]{Gu} specifies
the scales, shifts and conditional averages we use.

\paragraph{A single weight for both kernels.}
Use the regular blocks and the common last coordinate of
\cite[Section 2]{Gu}. With $N\ge d$, interpret $Z^l u^i v^j$
as $Z^l U^i V^j B^{N-i-j}$ for $i+j\le d$.
This is a linear identification with a common $B^N$.
Products in normalized coordinates are homogenized only once.
The regular system in block $l$ is $(x-J_l)Y'=DY$ with
$J_l e_{ij}=(l+j)e_{ij}$ and $D=\partial_U+\partial_V$
on the polynomial basis. The last coordinate has derivative
equal to itself plus the sum of the constant coordinates.
For a polynomial $F$ the coefficient of the exponential in
the compact minus sectorial solution on turn $k$ is
\begin{equation}\label{eval}
             \beta^N F(k-\gamma/\beta,k+y/\beta,z).
\end{equation}
Indeed the two kernel values on that turn are $-\gamma+k\beta$
and $y+k\beta$, while translation by $l$ contributes $z^l$.
Use the two determinations and the sectorial lift in
\cite[Sections 2.2--2.3]{Gu}. The selected variable $w$ has
value $k-t$ in both cases. Actual complex scalar multiples
of a column are taken in this same system.

\paragraph{Regular input.}
At infinity put $H(s)=e^{-\gamma s}/\Gamma(1+s)$ and
$\mathcal B e_{ij}=\beta^{N-i-j}e_{ij}$. We need $H(D)\mathcal B$.
For fixed $j$, take the chain $U^a(V-U)^j/a!$, $0\le a\le d-j$,
with the indicated homogenization. Identify its elements with
$s^{d-j-a}$ modulo $s^{d-j+1}$. Then $D$ multiplies by $s$ and
the constant frame takes $s^k$ to $H(s)\beta^{N-d}(\beta s)^k$.
As in Gu, Lemma 4.2, take the preimage of II, Theorem 9.4
modulo $s^{N-j+1}$ by multiplication by $s^{N-d}$. Both $H$
and its inverse preserve this tail, and the diagonal factors
are wide units. Thus exactly the first $N-d$ input coordinates
must vanish. The length agrees at both ends. Direct sum and
rational basis change give the required calibration.

Starting with this auxiliary constant, adjoin symmetric powers
of the frames of Lemma~\ref{desc} by \eqref{star}, using one
factor per chosen row. For a power of $\beta$ use the logarithmic
construction of Section 2. There are a fixed number of successive
applications. Use all multidegrees of sum at most $d$ in direct
sum. On each summand the Kummer source at $\omega=x^{-L}$
has residue $-D/L$ on the regular factor and zero on the others.
Monodromy translates both labels by $-1/L$ and fixes all
auxiliary indices. Thus II, Corollary 8.9 and Gu's marking and
pullback in Lemma 4.2 give the carried request $\mathcal R$
on these full sources for every starting translation.

\paragraph{Projection before the sectorial map.}
Project each symmetric factor to the symmetric power of its
chosen coordinate row, sum in the regular space, and apply
$Z^l\mapsto Z^l g^\eta$ with $g=1-Z$. These projections on
output coordinates are rational. Their values on frame columns
are precisely the desired products of entries, using the
monomial basis. The composite $P_0$ is horizontal since the
residue is independent of $l$ and acts trivially on the extra
factors. Its bit bounds are polynomial. Applying the sectorial
map $Y^{\rm s}$ gives the request on the list
\begin{equation}\label{list}
  Z^l g^\eta u^i v^j S,\qquad i+j\le d,\qquad
  S=\boldsymbol c^{\boldsymbol a},\quad |\boldsymbol a|\le d ,
\end{equation}
where all degree indices are nonnegative and each $l$ in the
shortened range below has separate inputs.

It would be unjustified to assume matching lengths of the
projected images. We instead use II, Proposition 6.3 on the
composite map $f=u_*Y^{\rm s}P_0$, where $u_*$ is Gu's arithmetic
twist. This map is carried by rational composition and Gu,
Lemma 4.3. The sectorial map in this assertion has no periods
in its coefficients. For source data $X$, put
$X_{\rm tr}=\mathcal T(u_*X)$, $X'=u_*^{-1}X_{\rm tr}$ (preimage)
at the target, and let $\operatorname{pr}$ reduce width. In the
sampling convention of Gu, Proposition 4.4,
\begin{align*}
 \ell(\operatorname{pr}Y^{\rm s}_{\rm t}P_{0,\rm t}\mathcal R_{\rm t},
                        \operatorname{pr}X')
 &\le \ell(f_{\rm t}\mathcal R_{\rm t},X_{\rm tr})\\
 &\le \mathbb E_{\rm s}\ell(f_{\rm s}\mathcal R_{\rm s},u_*X)
 \le \mathbb E_{\rm s}\ell(Y^{\rm s}_{\rm s}P_{0,\rm s}
                                  \mathcal R_{\rm s},X).
\end{align*}
The first inequality uses projection and the cost identity for a
preimage. The middle one uses the full carried domain request.
The last is contraction under the twist. Equivalently, one first
has $P_{0,\rm t}\mathcal R_{\rm t}\subseteq
\mathcal T(P_{0,\rm s}\mathcal R_{\rm s})$ by the image inclusion
in II, Proposition 6.3. Enlarging the first argument of the target
cost can only increase it. This gives the same bound by applying
Gu's twisted map to that larger request. Width compatibility
gives exactly \eqref{list} at the new width. Energy and length
of the moving data use only Gu's original maps. In particular
the proof does not require $c_j Q_h$ for an individual entry $c_j$ to be carried separately.

\section{Paying for denominators inside one complex run}
Here we adapt Gu, Proposition 6.1. The argument works for any
fixed coefficient tuple for which the full-frame construction
and cost inequality of Section~\ref{sec:scalar} give the list
\eqref{list}, with $S$ running over all monomials in the tuple
of degree at most $d$.

\paragraph{Parameters.}
Use Gu's parameters in Sections 3--6. For clarity, with $\Lambda$
the logarithm of the ambient infinite parameter, write
\[
 L=\lceil\exp(\Lambda^{0.5})\rceil,\quad
 T=\lceil\exp(\Lambda^{1.1})\rceil,\quad W=\log T,\quad
 \rho=(\log W)^{-1/100},\quad J_0=\lceil W^2(\log W)^{3/5}\rceil .
\]
Take $\mathcal I=[-J_0-10,J_0+10]\cap\Z$ in \eqref{split},
$k_*=\lceil20\log_2 L\rceil$, and
\[
 R=\lceil W^{100}\rceil,\quad N=2\lceil W^{20}\rceil,\quad
 D_c=\lceil W^4\rceil,\qquad \theta_i=(k_*-i)(2J_0+10).
\]
At range $\theta$ use $d=(\theta+1)D_c$ and
$l_\pm=2R\pm(R+\theta D_c)$. Use regular blocks at all
translations from $l_-$ to $l_+$. In \eqref{list} take
$l_-\le l\le l_+-\eta$. Denote this list by
$\mathcal L_\eta(\theta)$. Both degree bounds in \eqref{list}
are independent. We have $d=O(W^7)<N$, $m=o(D_c)$,
and $0\le\eta\le k_*m$. At pack $i<k_*$ request the sectorial
list $\mathcal L_{im}(\theta_i)$. For the last pack request
the single compact label $Z^{2R}$, with the same implicit weight.

\paragraph{A fixed reserve at the starting site.}
Prediction runs from a new site in pack $i+1$ to the old holes
in that pack, after arithmetic transfer. Put $\eta=(i+1)m$.
In Gu's notation multiply the old data by his damping scalar
$c_*=\exp(-T e^{-W^{3/4}/2})$ and predict as there. In the
preimage at the \emph{new} site in Gu, Section 6.1, replace the
last scalar $c_*$ by
\begin{equation}\label{reserve}
                      c_* b^{mJ},\qquad J=J_0+1.
\end{equation}
Only this preimage changes. Here $J$ is a bound on the
number of exterior parts on any successful path. It is chosen
before sampling.

Indeed $\big|\log |b^{mJ}|\big|=O_b(mJ)$ since $b$ is a fixed nonzero
number. Both $b^{mJ}$ and $b^{-mJ}$ are wide. On this complex
run their actions on the ambient fibre are inverse by II,
Theorem 5.5. Their graphs are free by II, Theorem 7.14, since
they are constant horizontal maps along the run. In particular
the kernel length bound for $c_*$ is unchanged. Multiplication
by the scalar in \eqref{reserve} uses the moving data only once
in the preimage construction of II, Lemma 7.5. The cost to
estimate at the starting site is now that of the desired columns
times \eqref{reserve}, at fraction $\rho$ in the larger fibre.
This leaves the new data compared to the original, unscaled
request. Neither $b^{-1}$ nor $b$ has to be transported across
an arithmetic passage as a scalar map. In particular the argument
would not justify cancelling $b$ inside $Q_h$.

Explicitly, let $\iota$ be the shifted inclusion from the new
system at width $(1-\rho)h$ into the old system at width $h$.
For the prediction $\widehat D$ from $c_*$ times the old data,
the new datum before undoing the shift is
$(c_* b^{mJ}\iota)^{-1}\widehat D$. For the shifted new request
$S_{\rm new}$ the identity being used is
\[
 \ell(S_{\rm new},(c_* b^{mJ}\iota)^{-1}\widehat D)
       =\ell(c_* b^{mJ}\iota S_{\rm new},\widehat D).
\]
It follows by mapping the quotient of $S_{\rm new}$ by the
intersection with that preimage onto the corresponding image
quotient. No inverse of the damping factor is used.

\paragraph{Exterior parts.}
If $s$ exterior parts have already begun, the common remaining
factor, besides $c_*$, is $b^{m(J-s)}$. On starting the next
exterior part with $s<J$, replace
$b^{m(J-s)} Z^l g^\eta u^i v^j S$ by the sum over $E$ of
\begin{equation}\label{terms}
 b^{m(J-s-1)}Z^l g^{\eta-m}u^i v^j S
       (1-Z)^m H_E(w,Z)\prod_{k\in\mathcal I\setminus E} R_k .
\end{equation}
Equality is \eqref{split}. The same equality holds on a
common determination of either lift by linearity in the actual
coefficients. In particular this is a sum with coefficients one
between columns. In applying the inclusion rule of II after
Proposition 6.9 we never multiply $Q_h$ by a nonrational
coefficient as a change of basis.

Increase $\theta$ by one at the expansion. Keep each summand
together as a single column for the entire exterior part. Its exceptional turns are in $E$, by \eqref{eval}.
After removing the residual scalar and $g^{\eta-m}$, the increase
in translation exponent, total label degree and coefficient degree is
at most $C m$ for some fixed $C$. This includes the contribution
of both $H_E$ and the product. Expanding coefficient representatives
therefore puts it in the rational span of the next enlarged list
with the reduced exponent and the common residual scalar.
Indeed $l\le l_+-\eta$, and $Cm<D_c$ eventually. The full
column before expansion of its coefficients is still defined
on the enlarged system since each new translation and degree
lies in range. Smaller systems embed by the coordinate inclusion
on regular blocks and the identity on the common last row.
Fixing $N$ throughout ensures that this also preserves the lifts.
The coefficient bit bounds and the logarithms of column sizes
on the switching charts increase by at most a polynomial in $W$.
There are only $\binom{n}{r}$ grouped terms per label.
All powers of the nonzero constant $b$ used on one path have
exponents at most $mJ$, so the bound is uniform in the path.
Thus Gu, Lemma 6.3 applies with the original exceptional set size
$r$ and the same far-side depth bound greater than $500T$.

\paragraph{Interior parts.}
At entry increase the range by one as in Gu, Section 6.4.
The initial compact column in the last comparison starts inside,
so its first expansion into a list takes place at this entry.
On this entire part multiply all columns of both his ordinary
and local lists by $b^{m(J-s)}$, using the current count $s$.
The enlarged ordinary columns through total label degree $d-1$ cover
the preceding terms, since $Cm=o(D_c)$, and at the last pack
they cover the initial compact label as well. At entry any
change of logarithm translates both $u,v$ by an integer, preserving the
degree bounds. Only rational changes between columns with the
same remaining factor are used. At exit only the local list
with exponent $\eta$ is needed. The restored power is that of
$1-Z$, while the scalar reserve stays at its reduced value.

For detail, the real intervals may be taken as
$[l_-,l_++d]$ and $[l,l+\eta+d]$ as in Gu, with unused points
allowed at the right. For each fixed coefficient monomial the
gap operator $C$ of Gu, Section 5.2 preserves translation
indices and $C-1$ lowers total degree in $u,v$. In particular
it preserves the sum $\mathcal V$ of the ordinary span through
degree $d-1$ and the local span $\mathcal L$. On a gap at
distance greater than $\eta+d+1$ from the ends of the long
interval, the first and last $\eta$ powers each span the
residues modulo $(1-Z)^\eta$. On these two sets $C$ acts
respectively by identity and a full turn, by Gu (2.11).
In coordinates $u,v-u$ the latter translates only $u$ by
a unit step. Its difference from identity maps degree at
most $d$ onto degree at most $d-1$ by triangular elimination.
For $F\in\mathcal V$, the residue of $CF$ has degree at most
$d-1$. Antidifference this residue for identity minus the
full turn and subtract its last representative from its first.
This gives $F_0\in\mathcal L$ with $C(F-F_0)\in\mathcal L$,
hence $\mathcal V=\mathcal L+C^{-1}\mathcal L$. The case
$\eta=0$ is immediate. All operations take place
at a fixed coefficient monomial. Then take the sum. No
independence of those monomials is needed. Rational coefficients
of polynomial bit size suffice by minors. The inward derivative
ratio on a common gap is bounded by
$\sqrt{(\eta+d)/(l_+-l_-+d)}=O(W^{-93/2})$. Thus the Green
comparison of Gu, Lemma 5.3, including its common shift at the
ends, applies unchanged.

\paragraph{Merger and budget.}
A path with $s$ exterior parts has made at most $2s+1$ range
increases before merger. The remainder $b^{m(J-s)}$ is now
expanded as a polynomial in the coefficient entries, of degree
at most $C m(J-s)$ with polynomial bit bounds. The remaining
range increments number at least
\[
        2J_0+10-(2s+1)=2(J-s)+7 .
\]
They absorb this degree since $Cm<D_c$. In particular one need
not fit the entire unused reserve into one enlargement. A full
turn adjustment at merger preserves the factor $g^{\eta-m}$
and the degree bounds. The terminal columns therefore belong
to the rational span of the old list at exponent $im$ times
$c_*$, with zero shift on the latter. This is the second place
where the use of actual scalar multiples is essential.

\paragraph{Comparison and iteration.}
There is no additional cost at the changes of list. At an
exterior start the active bumps vanish. At inner entry the same
$2\sigma$ charge as in Gu covers the ordinary columns. On a
moving edge the remaining scalar is constant and the shifts
of Gu, Section 6.4 are unchanged. In particular the total
exceptional-turn allowance is $J_0r\epsilon_0=o(\rho)$.
The number of levels is polynomial in $L$, with uniformly
polynomially many columns per node. The local heat inequality
of II, Proposition 7.13 is used once on the whole list. The
initial shift bound in Gu (6.7), the failure convention and
the exact sampling of his Section 3.2 therefore give the same
worst mean deficit bound. Energy and length were addressed at
\eqref{reserve}. This proves the required version of Gu,
Proposition 6.1.

The first sectorial request has polynomially many columns in
$W$, hence length and initialization energy $L^{o(1)}$ in the
normalized units of Gu, Section 7. Alternate the arithmetic
and local comparisons $k_*$ times. Auxiliary maps can be prepared
for all rounds, with the same bounds on representatives, and the
moving datum occurs once in each step. Consequently the
persistence and numerical error sums of that section apply.
At width $T(1-\rho)^{2k_*}=TL^{-o(1)}$ the resulting energy and
worst mean length are at most $L^2$ with the compact column for
$Z^{2R}$ included with sampling. As in Gu, Section 7, first
take the preimage along the subconnection with just the constant
regular coordinate $y_0$ in block $2R$ and the last coordinate
$v_0$ free. Here $y_0'=0$, $v_0'=v_0+y_0$. The column has
entries $\beta^N(1,e^{x-2R}-1)$. Now apply the horizontal map
$e^{2R}\beta^{-N}(y_0+v_0)$. Both graphs are free on this
complex run. The preimage along an injection and then the
image preserve the bounds. This gives the forbidden exponential
of Gu, Proposition 3.1 and II, Section 11.

\begin{proof}[Conclusion of the proof of Theorem~\ref{pair}]
The contradiction proves $t$ transcendental over $K(z)$
for each of the two choices. A putative algebraic equation
over $\PP(e)$ involves only finitely many ordinary coefficients
up to algebraic extension. Choose the rows for those coefficients
in Lemma~\ref{desc}. Since $\beta$ belongs to $K$ and is nonzero,
the equation would make the corresponding $t$ algebraic over
$K(z)$. Finally when $e$ is transcendental over $\PP$, a nonzero
polynomial in two variables over $\PP$ stays nonzero in the
second variable on substituting $e$ for the first. Since
$\PP(e,y)=\PP(e,\delta)$, this proves both pair assertions.
\end{proof}

\section{Two consequences}
\begin{corollary}[Fres\'an--Jossen at one]
Under the inputs for the pair assertions of Theorem~\ref{pair},
$2\pi i,e^{-1},E_1(1)$ are algebraically independent over $\Q$.
\end{corollary}
\begin{proof}
The first number is transcendental and belongs to $\PP$.
The last two generate $\PP(e,\delta)$ over $\PP$, of
transcendence degree two by the second pair.
\end{proof}
This is \cite[Conjecture 12.6.5]{FJ} at $\alpha=1$. The
earlier note \cite{Tate} gives this specialization with
different inputs by adjoining only a Tate period. Here the
coefficient field includes all ordinary periods. The two
applications of \eqref{eval} do not prove independence of
$e,\gamma,\delta$ together over $\PP$. The label $v-u$
is invariant under the full turn and its numerical value
$(y+\gamma)/\beta$ has not been supplied as an ordinary
coefficient.

\begin{corollary}[Gamma derivatives]
With the same inputs, for each $r\in\Q\setminus\Z_{\le0}$
and $n\ge1$, $e$ and $\Gamma^{(n)}(r)$ are algebraically
independent over $\PP$. The field obtained by adjoining $e$
and all these derivatives to $\PP$ is exactly $\PP(e,\gamma)$.
\end{corollary}
\begin{proof}
First let $r=p/q>0$ with positive integers $p,q$.
By the beta integral \cite[5.12.1]{DLMF},
\[
 \prod_{j=1}^{q-1}B(jr,r)=\frac{\Gamma(r)^q}{\Gamma(p)} .
\]
The integrands are algebraic and integrable, so
$\Gamma(r)\in\PP^\times$. Moreover
\[
 \frac{\Gamma(r+x)}{\Gamma(r)}
      =\frac{\Gamma(1+x)}{(r+x)B(r,1+x)} .
\]
The denominator has constant term one and coefficients in
$\PP$. Indeed the coefficient of $x^a$ in the beta factor
is the integral of $t^{r-1}\log^a(1-t)/a!$ on $(0,1)$.
Replace the logarithmic factor including the factorial by
$(-1)^a$ times the ordered integral of $\prod_i ds_i/(1-s_i)$
over $0<s_1<\cdots<s_a<t$. This is absolutely convergent
after integration in $t$, and differentiation is justified
locally by the integrable majorant $t^{r-1}(1-t)^{-1/2}$
for the generating integrand. Now \cite[5.7.3]{DLMF} gives
\[
 \log\Gamma(1+x)=-\gamma x+
 \sum_{a\ge2}(-1)^a\zeta(a)x^a/a .
\]
Here $\zeta(a)$ is the integral of $(1-t_1\cdots t_a)^{-1}$
on the unit $a$-cube by geometric expansion. Consequently
\[
    \Gamma^{(n)}(r)=\Gamma(r)\bigl((-\gamma)^n+
                   P_{r,n}(\gamma)\bigr),
    \qquad P_{r,n}\in\PP[X],\quad \deg P_{r,n}<n .
\]
For negative nonintegral $r$ the recurrence for Gamma reduces
to the positive case by a rational factor regular and nonzero
at $x=0$. A nonconstant polynomial of a transcendental element
over $\PP(e)$ is transcendental over that field. Finally
$\Gamma'(1)=-\gamma$ gives the reverse field inclusion.
\end{proof}
For related results on Gamma values and arithmetic Gevrey
series see \cite{FR}. The parity-family questions of
\cite{FB,Mouaden,Earlier} concern
relations among derivatives over algebraic numbers. Our
assertion pairs one derivative at a time with $e$ over a
larger base. Over this base the derivatives alone generate
a field of transcendence degree one.

\paragraph{Provenance.}
This manuscript was primarily generated with OpenAI Codex,
used for the mathematical arguments, drafting, literature
search and adversarial checks. No part has been checked and
understood by a human. Finite computations test individual
identities and do not certify the comparison arguments.

\end{document}